\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\ifXeTeX
  \usepackage{fontspec}
\else
  \usepackage[utf8]{inputenc}
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{observation}[theorem]{Observation}
\newtheorem{claim}{Claim}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Ostar}{O^{*}}
\newcommand{\gain}{\operatorname{gain}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\sw}{\mathrm{sw}}

\title{Faster Dual Coloring via Random Partial Modulators}
\author{O\u{g}uz Tonyal\i{}\\ \small Independent researcher\\ \small \texttt{oguztonyali32@gmail.com}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In \textsc{Dual Coloring} we are given a graph $G$ on $n$ vertices and an integer $k$, and ask whether $G$ can be
properly colored with $n-k$ colors. Akmal and Koana (ISAAC~2025) gave a randomized algorithm running in time
$\Ostar(2^{3k/2})\subseteq\Ostar(2.8285^k)$ and asked whether $\Ostar(2^k)$ is possible. We give a randomized algorithm
with one-sided error running in time $\Ostar(2^{4k/3})\subseteq\Ostar(2.5199^k)$, with a short proof that can be checked
by hand. A refined version of the same algorithm runs in time $\Ostar(2.2469^k)$; its analysis uses a solution of a
linear program that is verified by computer in exact arithmetic.

Akmal and Koana put all vertices of a packing of co-triangles into a set $S$ and then solve the problem in time
$\Ostar(2^{|S|})$. We show that the second step works for every set $S$, provided one only looks for colorings in which
every color class has at most two vertices outside $S$. This allows us to put each packed vertex into $S$ only with some
probability, which is much cheaper. The main difficulty is to bound the probability that some optimal coloring survives
this sampling. We fix an optimal coloring that agrees with the packing as much as possible, and turn the consequences of
this choice into linear inequalities.
\end{abstract}

\section{Introduction}

Every graph $G$ on $n$ vertices can be properly colored with $n$ colors. \textsc{Dual Coloring}, also called
$(n-k)$-\textsc{Coloring}, asks whether $k$ of these colors can be \emph{saved}, that is, whether $\chi(G)\le n-k$. The
problem is fixed-parameter tractable in $k$. Chor, Fellows and Juedes~\cite{CFJ04} gave a linear kernel using crown
reductions, and Li, Ding, Yang and Rong~\cite{LDYR21} a kernel with $(2+\varepsilon)k$ vertices; together with
$2^n$-time coloring algorithms this gives time $\Ostar(4^{(1+\varepsilon)k})$. The algorithms of Gutin, Majumdar,
Ordyniak and Wahlstr\"om~\cite{GMOW21} run in time $\Ostar(4^k)$. Recently Akmal and Koana~\cite{AK25} gave a randomized
algorithm with running time $\Ostar(2^{3k/2})$, and asked whether \textsc{Dual Coloring} can be solved in time
$\Ostar(2^k)$.

\paragraph{Our results.}
\begin{theorem}\label{thm:hand}
\textsc{Dual Coloring} can be solved by a randomized algorithm with one-sided error (``yes'' answers are always correct)
in time $\Ostar(2^{4k/3})\subseteq\Ostar(2.5199^k)$.
\end{theorem}

\begin{theorem}\label{thm:main}
\textsc{Dual Coloring} can be solved by a randomized algorithm with one-sided error in time $\Ostar(c^k)$ for a constant
$c\le 2.246813<2.2469$.
\end{theorem}

Both bounds improve on $2^{3k/2}\approx 2.8284^k$. Both are obtained by the same algorithm with different parameters,
and by the same analysis. The proof of Theorem~\ref{thm:hand} (Section~\ref{sec:hand}) is short and uses no computer.
The proof of Theorem~\ref{thm:main} (Section~\ref{sec:main}) uses a solution of a linear program with $3445$
constraints, too many to check by hand; a computer program checks it in exact rational and interval arithmetic.

The question of Akmal and Koana remains open. Our algorithm does not answer it: on some inputs it needs time
$2.18^k$ (Section~\ref{sec:limits}).

\paragraph{Related work.}
For $k$-\textsc{Coloring} with fixed $k$, Pratt~\cite{Pra26} and Zamir~\cite{Zam26} recently broke the $2^n$ barrier.
Exact algorithms for set cover and set partition with sets of bounded size~\cite{Bjo10,BHKK17} are closely related to our
setting. Indeed, saving many colors means covering the vertices of the complement graph by few cliques.

\paragraph{Organisation.}
Section~\ref{sec:overview} explains the ideas informally. Section~\ref{sec:prelim} fixes notation.
Section~\ref{sec:Scompat} gives the $\Ostar(2^{|S|})$ algorithm for an arbitrary set $S$, and Section~\ref{sec:alg} the
complete algorithm. Section~\ref{sec:install} collects the facts about one well-chosen optimal coloring on which the
analysis rests, and Section~\ref{sec:time} turns a bound on a probability into a running time. Sections~\ref{sec:hand}
and~\ref{sec:main} prove Theorems~\ref{thm:hand} and~\ref{thm:main}. Section~\ref{sec:limits} discusses limits of the
method, and Section~\ref{sec:checks} the computer verification.

\section{Overview}\label{sec:overview}

\paragraph{The complement graph.}
Let $H=\overline G$ be the complement of $G$. A color class of $G$ is an independent set of $G$, that is, a clique of $H$.
So a coloring of $G$ is a partition of $V(H)$ into cliques, and a class $C$ saves $|C|-1$ colors compared with the trivial
coloring. We call the number of saved colors the \emph{gain} of the partition. The question is whether $H$ has a
partition into cliques of gain at least $k$. From now on we work only in $H$.

\paragraph{The algorithm of Akmal and Koana.}
Akmal and Koana first take an inclusion-maximal packing $\mathcal T$ of triangles in $H$. If $|\mathcal T|\ge k/2$,
the triangles alone give gain $2|\mathcal T|\ge k$, and the answer is yes. Otherwise let $S=V(\mathcal T)$, so
$|S|<3k/2$. Every triangle of $H$ meets $S$, because $\mathcal T$ is maximal. Hence every clique of $H$ has at most two
vertices outside $S$. They show that, under this condition, an optimal partition can be found in time $\Ostar(2^{|S|})$,
which gives $\Ostar(2^{3k/2})$. Counted per saved color: every packed triangle saves two colors and multiplies the running
time by $2^3$, that is, by $2^{3/2}\approx2.83$ per saved color.

\paragraph{Sampling the packing.}
We first show that the $\Ostar(2^{|S|})$ algorithm works for \emph{every} set $S$, if we only look for partitions in which
every class has at most two vertices outside $S$ (Lemma~\ref{lem:Scompat}). We call such partitions
\emph{$S$-compatible}. So $S$ need not contain all vertices of $\mathcal T$.

Suppose, to get intuition, that every packed triangle is a class of some optimal partition $\Pi^*$. Put every vertex of
$V(\mathcal T)$ into $S$ independently with probability $q$. A packed triangle meets the condition as soon as one of its
three vertices is in $S$, which happens with probability $1-(1-q)^3$. One trial costs $2^{|S|}$, which is $(1+q)^3$ per
triangle in expectation. We repeat the trial until $\Pi^*$ is $S$-compatible, so the expected total work is a product
over the packed triangles of $(1+q)^3/(1-(1-q)^3)$. For $q=\frac12$ this is $27/7$ per triangle, or
$\sqrt{27/7}\approx1.96$ per saved color, and the best $q$ gives $2\sqrt2-1\approx1.83$. This is much better than $2.83$.

\paragraph{The difficulty.}
In general, the packed triangles need not be classes of any optimal partition. Figure~\ref{fig:blocked} shows a packed
triangle $\{a,b,c\}$ while the only optimal partition uses the triangles $\{a,x,y\}$, $\{b,x',y'\}$ and
$\{c,x'',y''\}$. The vertices $x,y,\dots$ are not packed and are never put into $S$. So the class $\{a,x,y\}$ is
$S$-compatible only if $a$ itself is in $S$, and the three classes are $S$-compatible together only with probability
$q^3$, instead of $1-(1-q)^3$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[v/.style={circle,fill=black,inner sep=1.5pt},scale=0.85]
\coordinate (a) at (90:1);  \coordinate (b) at (210:1); \coordinate (c) at (330:1);
\coordinate (x) at (72:2.4); \coordinate (y) at (108:2.4);
\coordinate (x1) at (192:2.4); \coordinate (y1) at (228:2.4);
\coordinate (x2) at (312:2.4); \coordinate (y2) at (348:2.4);
\fill[gray!25] (a)--(x)--(y)--cycle; \fill[gray!25] (b)--(x1)--(y1)--cycle; \fill[gray!25] (c)--(x2)--(y2)--cycle;
\draw (a)--(x)--(y)--(a); \draw (b)--(x1)--(y1)--(b); \draw (c)--(x2)--(y2)--(c);
\draw[very thick,dashed] (a)--(b)--(c)--(a);
\foreach \p in {a,b,c,x,y,x1,y1,x2,y2} \node[v] at (\p) {};
\node[right=2pt] at (a) {$a$}; \node[above left=0pt] at (b) {$b$}; \node[above right=0pt] at (c) {$c$};
\node[above right=0pt] at (x) {$x$}; \node[above left=0pt] at (y) {$y$};
\node[left=2pt] at (x1) {$x'$}; \node[below=2pt] at (y1) {$y'$};
\node[below=2pt] at (x2) {$x''$}; \node[right=2pt] at (y2) {$y''$};
\end{tikzpicture}
\caption{The graph $H$ consists of the drawn edges. The packed triangle $\{a,b,c\}$ (dashed) is \emph{blocked}: the
optimal partition uses the three shaded triangles. The packing and a maximum matching of the unpacked vertices
($xy$, $x'y'$, $x''y''$) give gain $5$, while the optimum is $6$.}\label{fig:blocked}
\end{figure}

\paragraph{Paying for blocked units.}
Such losses are paid for by gain that the packing alone cannot explain. Before sampling, the algorithm computes the gain
$\beta$ of an easy partition: the packed cliques, a maximum matching among the unpacked vertices, and singletons. In
Figure~\ref{fig:blocked}, $\beta=5$. If $\beta\ge k$ it answers yes at once. So when sampling is needed, every optimal
partition has gain larger than $\beta$, and the analysis has to show that this extra gain makes up for the lower success
probability.

For this we fix, among all partitions of gain at least $k$, a partition $\Pi^*$ that contains as many packed cliques as
possible. Call a packed clique that is not a class of $\Pi^*$ \emph{blocked}. If $W$ is a set of blocked cliques, we can
replace the classes of $\Pi^*$ inside $V(W)$ by the cliques of $W$ themselves, and cut the other classes. The new
partition contains more packed cliques, so by the choice of $\Pi^*$ its gain is less than $k$. This shows that $\Pi^*$
has at most $|W|-1$ classes inside $V(W)$ (Lemma~\ref{lem:blocked}), a condition of Hall type. Together with simple
counting facts it gives a few linear inequalities on the numbers of classes of each ``type''. The type records how many
vertices of a class come from which part of the packing. The probability that $\Pi^*$ survives the sampling is a product
over its classes, so its logarithm is a linear function of the same numbers. Adding the inequalities with suitable
weights bounds this logarithm. For Theorem~\ref{thm:hand} five inequalities and explicit weights suffice
(Section~\ref{sec:hand}).

For Theorem~\ref{thm:main} the algorithm first removes cliques with at least $9$ vertices, then packs cliques of sizes
$8,7,\dots,3$ in layers, and samples every layer with its own probability. It also chooses packings that cannot be improved by exchanging one packed clique for two
others. This excludes the situation of Figure~\ref{fig:blocked}, where $\{a,x,y\}$ and $\{b,x',y'\}$ could replace
$\{a,b,c\}$. The weights are then found by a linear program.

\section{Preliminaries}\label{sec:prelim}

All graphs are finite and simple. Let $H=\overline G$ and $n=|V(H)|$. A \emph{clique partition} of $H$ is a partition
of $V(H)$ into cliques; we call its parts \emph{classes}. We write $\theta(H)$ for the minimum number of classes, so
that $\chi(G)=\theta(H)$. The \emph{gain} of a clique partition $\Pi$ is
\[
\gain(\Pi)=n-|\Pi|=\sum_{C\in\Pi}(|C|-1),
\]
and $\gain(H)=n-\theta(H)$. Thus $(G,k)$ is a yes-instance of \textsc{Dual Coloring} if and only if $\gain(H)\ge k$.
A nonempty subset of a clique is a clique. $\nu(F)$ denotes the size of a maximum matching of a graph $F$.
$\Ostar(\cdot)$ suppresses factors polynomial in $n$.

\begin{definition}
Let $S\subseteq V(H)$. A clique partition $\Pi$ is \emph{$S$-compatible} if $|C\setminus S|\le 2$ for every
$C\in\Pi$. Let $\theta_S(H)$ be the minimum number of classes of an $S$-compatible clique partition.
\end{definition}

Clearly $\theta_S(H)\ge\theta(H)$, $\theta_{V(H)}(H)=\theta(H)$ and $\theta_\emptyset(H)=n-\nu(H)$.

\section{Compatible partitions in time $\Ostar(2^{|S|})$}\label{sec:Scompat}

\begin{lemma}\label{lem:Scompat}
There is a randomized algorithm that, given $H$ and $S\subseteq V(H)$, outputs a number $\vartheta\ge\theta_S(H)$ in time
$\Ostar(2^{|S|})$, and outputs $\vartheta=\theta_S(H)$ with probability at least $1-2^{-n}$.
\end{lemma}

The idea is the following. An $S$-compatible partition consists of a ``skeleton'' outside $S$, namely a matching and some
single vertices, together with cliques inside $S$ attached to the skeleton. A Pfaffian counts the skeletons. An
inclusion--exclusion over the subsets $X\subseteq S$ keeps exactly those choices of attached cliques that cover $S$.
The proof follows Bj\"orklund~\cite{Bjo10}.

\begin{proof}
Let $T=V(H)\setminus S$. For $a\subseteq T$ let $N_S(a)$ be the set of vertices of $S$ that are adjacent to all vertices
of $a$.

\begin{claim}[structure]
An $S$-compatible clique partition is the same as the following data: a matching $M$ in $H[T]$ with $h$ edges; the
$|T|-2h$ remaining vertices of $T$, called \emph{single}; for each \emph{anchor} $a$ (an edge of $M$ or a single vertex)
a clique $Q_a\subseteq N_S(a)$, possibly empty; and $f$ nonempty \emph{free} cliques $Q'_1,\dots,Q'_f\subseteq S$; such
that the sets $Q_a$ and $Q'_j$ partition $S$. The number of classes is $|T|-h+f$.
\end{claim}
Indeed, every class contains $0$, $1$ or $2$ vertices of $T$, and if it contains two, they are adjacent. The classes
with two vertices of $T$ give the matching $M$, those with one give the single vertices, and those with none are the free
cliques. A class with a nonempty part $a$ in $T$ is $a\cup Q_a$, and it is a clique exactly when $Q_a$ is a clique
contained in $N_S(a)$. There are $h$ classes with two vertices of $T$, $|T|-2h$ classes with one, and $f$ with none.

\begin{claim}[covering suffices]
If in the claim above we only require the sets $Q_a$ and $Q'_j$ to \emph{cover} $S$, the minimum of $|T|-h+f$ does not
change.
\end{claim}
Indeed, from a covering we obtain a partition with the same anchors by deleting every vertex of $S$ from all but one of
the cliques containing it, and dropping free cliques that become empty. Subsets of cliques are cliques, so the result is
valid, and $f$ does not increase.

\begin{claim}[algebraic test]
For all $h,f$ there is a polynomial $F_{h,f}$ such that $F_{h,f}\not\equiv0$ if and only if a covering structure with
parameters $(h,f)$ exists.
\end{claim}
Introduce independent indeterminates $w_{v,a}$ for $v\in S$ and every anchor $a$, $w'_{v,j}$ for $v\in S$ and
$1\le j\le |S|$, $y_e$ for $e\in E(H[T])$, and $u_{x,i}$ for $x\in T$ and $1\le i\le d$, where $d=|T|-2h$. For
$X\subseteq S$ let
\[
C_a(X)=\sum_{\substack{Q\subseteq X\cap N_S(a)\\ Q\text{ clique}}}\ \prod_{v\in Q}w_{v,a},\qquad
C'_j(X)=\sum_{\substack{Q\subseteq X\\ Q\text{ clique}}}\ \prod_{v\in Q}w'_{v,j},
\]
where the empty clique contributes $1$. Let $A_X$ be the skew-symmetric matrix indexed by
$T\cup\{\delta_1,\dots,\delta_d\}$ with $A_X[x,y]=y_{xy}C_{xy}(X)$ for $xy\in E(H[T])$ (with $x$ before $y$ in a fixed
order) and $A_X[x,\delta_i]=u_{x,i}C_x(X)$. All other entries above the diagonal are $0$. Define
\[
F_{h,f}=\sum_{X\subseteq S}(-1)^{|S\setminus X|}\,\Pf(A_X)\prod_{j=1}^{f}\bigl(C'_j(X)-1\bigr).
\]
A perfect matching of the graph underlying $A_X$ matches each $\delta_i$ with a vertex of $T$, and the remaining $2h$
vertices of $T$ by $h$ edges of $H[T]$. So, when $\Pf(A_X)\prod_j(C'_j(X)-1)$ is expanded, every monomial corresponds to
a choice of a matching $M$ with $h$ edges, an assignment of the single vertices to $\delta_1,\dots,\delta_d$, a clique
$Q_a\subseteq X\cap N_S(a)$ for every anchor, and nonempty cliques $Q'_j\subseteq X$. The monomial determines the choice:
the $y$- and $u$-variables give the matching and the assignment, and the $w$- and $w'$-variables give the cliques.
Its coefficient is $\pm1$, and the sign depends only on the matching, not on $X$. Let $U$ be the union of the chosen
cliques. The monomial appears exactly for the sets $X$ with $U\subseteq X\subseteq S$, and
$\sum_{U\subseteq X\subseteq S}(-1)^{|S\setminus X|}$ equals $1$ if $U=S$ and $0$ otherwise. Hence $F_{h,f}$ is a sum
of distinct monomials with coefficients $\pm1$, one for each choice that covers $S$. This proves the claim. By the two
previous claims,
\[
\theta_S(H)=\min\{|T|-h+f : F_{h,f}\not\equiv 0\}.
\]

\begin{claim}[evaluation]
In time $\Ostar(2^{|S|})$ we can decide for all pairs $(h,f)$ whether $F_{h,f}\not\equiv0$, so that with probability at
least $1-2^{-n}$ all answers are correct, and a pair is never declared nonzero if $F_{h,f}\equiv0$.
\end{claim}
We may assume $n\ge 3$. By Bertrand's postulate there is a prime $P$ with $6n^5\le P\le 12n^5$. We find one by testing
the integers of this interval in increasing order by trial division, in time polynomial in $n$. Arithmetic in
$\mathbb F_P$ then takes polynomial time. A monomial of $F_{h,f}$ contains at most $n$ variables $y,u$, and at most
$n\cdot|S|$ variables $w,w'$, since there are at most $n$ cliques with at most $|S|$ vertices each. So the total degree
of $F_{h,f}$ is at most $3n^2$. By the Schwartz--Zippel lemma~\cite{Sch80,Zip79}, a nonzero $F_{h,f}$ vanishes at a
uniformly random point of $\mathbb F_P$ with probability at most $3n^2/P\le 1/(2n^3)$, while a zero polynomial always
vanishes. We evaluate each $F_{h,f}$ at $n$ independent random points and declare it nonzero if at least one value is
nonzero. A nonzero $F_{h,f}$ is then missed with probability at most $(2n^3)^{-n}\le 2^{-n}/n^3$. There are at most
$(n+1)^2\le n^3$ pairs, so by the union bound all pairs are classified correctly with probability at least $1-2^{-n}$.

For the running time: for each anchor $a$ the values $C_a(Y)$, $Y\subseteq N_S(a)$, are given by the recurrence
$\phi(\emptyset)=1$, $\phi(Y)=\phi(Y\setminus v)+w_{v,a}\,\phi((Y\setminus v)\cap N(v))$ for any $v\in Y$, in time
$\Ostar(2^{|N_S(a)|})$; then $C_a(X)=\phi(X\cap N_S(a))$. The values $C'_j$ are computed in the same way. For each of the
$n$ evaluation points, each of the $2^{|S|}$ sets $X$ and each of the $O(n^2)$ pairs $(h,f)$, the Pfaffian is computed in
polynomial time by a division-free elimination algorithm~\cite{Rote01}.

\emph{Output.} We output the minimum of $|T|-h+f$ over all pairs $(h,f)$ declared nonzero, and $n$ if no pair is declared
nonzero. The pair $(0,|S|)$, where all classes are singletons, always has $F_{0,|S|}\not\equiv0$ and value $n$, and the
partition into singletons is $S$-compatible, so $\theta_S(H)\le n$. Hence the output is never smaller than
$\theta_S(H)$, and it equals $\theta_S(H)$ whenever all pairs are classified correctly.
\end{proof}

\begin{remark}
If $H-S$ is triangle-free, every clique partition is $S$-compatible, and Lemma~\ref{lem:Scompat} becomes the
co-triangle modulator lemma of~\cite[Lemma~6]{AK25}. There, triangle-freeness is used only to guarantee that classes
have at most two vertices outside $S$; here this is part of the definition. Akmal and Koana use subset convolution over a
squarefree polynomial ring, while we use inclusion--exclusion over $X\subseteq S$.
\end{remark}

\section{The algorithm}\label{sec:alg}

\begin{definition}[swap-optimal packing]
Let $F$ be a graph and $j\ge 3$. A $K_j$-packing $\cK$ (a set of pairwise disjoint $j$-cliques of $F$) is
\emph{swap-optimal} if it is inclusion-maximal and there is no $Q\in\cK$ together with two disjoint $j$-cliques of
$F$ that meet $V(\cK)$ only in vertices of $Q$.
\end{definition}

In other words, no packed clique can be exchanged for two new ones.

\begin{observation}\label{obs:swap}
For fixed $j$, a swap-optimal $K_j$-packing can be computed in polynomial time. Start from a maximal packing. As long as
some $Q$ violates the condition, replace $Q$ by the two cliques and make the packing maximal again. Each replacement
increases the size of the packing, so there are at most $|V(F)|/j$ of them, and each search takes time $n^{O(j)}$.
\end{observation}

Fix an integer $L\ge 3$ and probabilities $q_3,\dots,q_L\in(0,1]$. The algorithm $\mathrm{ALG}_L(q)$ on input $(H,k)$:

\begin{enumerate}[label=\textbf{(A\arabic*)},leftmargin=*]
\item \textbf{Large cliques.} As long as the remaining graph contains a $K_{L+1}$, extend it to an inclusion-maximal
clique of the remaining graph and remove it. Let $A$ be the set of removed vertices and $g_A$ the total gain of these
cliques, that is, $|A|$ minus their number. Every removed clique has at least $L+1$ vertices, so
$|A|\le\frac{L+1}{L}g_A$.
\item \textbf{Layers.} Let $H_{L+1}=H-A$. For $j=L,L-1,\dots,3$: let $\cK_j$ be a swap-optimal $K_j$-packing of
$H_{j+1}$, let $V_j=V(\cK_j)$ and $p_j=|\cK_j|$, and let $H_j=H_{j+1}-V_j$.
\item \textbf{Rest.} Let $O=V(H_3)$ and $\mu=\nu(H[O])$.
\item \textbf{Base.} Let $\beta=g_A+\sum_{j=3}^{L}(j-1)p_j+\mu$. If $\beta\ge k$, answer \emph{yes}.
\item \textbf{Sampling.} Repeat $N$ times, with $N$ as in Lemma~\ref{lem:time}: put each vertex of $V_j$ into a set $R$
independently with probability $q_j$ (for every $j$); let $S=A\cup R$; run the algorithm of Lemma~\ref{lem:Scompat}; if
it returns a value at most $n-k$, answer \emph{yes}.
\item Answer \emph{no}.
\end{enumerate}

For $L=3$ there is only one layer, a packing of triangles; for Theorem~\ref{thm:hand} it can be any inclusion-maximal
triangle packing.

\begin{observation}\label{obs:free}
$H_{j+1}$ is $K_{j+1}$-free for $j=L,\dots,3$, and $H[O]=H_3$ is triangle-free. Indeed $H_{L+1}=H-A$ is $K_{L+1}$-free by
(A1), and $H_j=H_{j+1}-V_j$ is $K_j$-free because $\cK_j$ is maximal.
\end{observation}

\paragraph{Yes answers are correct.}
In (A4), the removed large cliques, the packed cliques, the edges of a maximum matching of $H[O]$ and the remaining
vertices as singletons form a clique partition of gain $\beta$. In (A5), the value returned is at least
$\theta_S(H)\ge\theta(H)$, so a value at most $n-k$ shows $\gain(H)\ge k$. Steps (A1)--(A4) take polynomial time for
fixed $L$.

\begin{table}[h!]
\centering
\begin{tabular}{@{}ll@{}}
\toprule
$H$, $n$ & complement of the input graph, number of vertices\\
$\gain(\Pi)$, $\theta_S(H)$ & $n-|\Pi|$; fewest classes of an $S$-compatible partition (Section~\ref{sec:prelim})\\
$L$, $q_j$ & largest layer, sampling probability of layer $j$\\
$A$, $g_A$ & vertices and gain of the large cliques of (A1)\\
$\cK_j$, $V_j$, $p_j$ & packing of layer $j$, its vertex set, its number of cliques\\
$O$, $\mu$ & remaining vertices, $\nu(H[O])$\\
$\beta$ & base gain (A4)\\
$\Pi^*$, units & chosen optimal partition, large and packed cliques (Section~\ref{sec:install})\\
$s_j$, $t_j$ & numbers of installed and blocked units of layer $j$\\
$x$, $u$, $r$ & see before Lemma~\ref{lem:R}\\
$\tau=(i_L,\dots,i_3;o)$, $n_\tau$, $\pi_\tau$ & class type, number of classes of type $\tau$, survival probability\\
\bottomrule
\end{tabular}
\caption{Notation used in the analysis.}\label{tab:notation}
\end{table}

\section{The optimal partition $\Pi^*$ and its constraints}\label{sec:install}

Throughout this section $(H,k)$ is a yes-instance with $\beta<k$, that is, the algorithm reaches step (A5). In
particular $k\ge1$.

\paragraph{Units, installing, blocking.}
The \emph{units} are the large cliques removed in (A1) and the packed cliques of all layers. Let $\cU$ be the set of
units. Units are pairwise disjoint cliques. For a clique partition $\Pi$ and a set $W\subseteq\cU$ of units, write
$V(W)=\bigcup_{Q\in W}Q$ and
\[
\Pi_W=W\cup\{C\setminus V(W): C\in\Pi,\ C\not\subseteq V(W)\}.
\]
So $\Pi_W$ is obtained from $\Pi$ by making the units of $W$ classes and removing their vertices from the other classes.
It is again a clique partition; we say that it \emph{installs} $W$. A unit is \emph{installed} in $\Pi$ if it is a class
of $\Pi$, and \emph{blocked} otherwise.

\begin{lemma}[installation identity]\label{lem:identity}
$\gain(\Pi_W)=\gain(\Pi)-|W|+|\{C\in\Pi: C\subseteq V(W)\}|$.
\end{lemma}
\begin{proof}
$|\Pi_W|=|W|+|\{C\in\Pi:C\not\subseteq V(W)\}|$, and the gain is $n$ minus the number of classes.
\end{proof}

Since $k\le\gain(H)$, there are clique partitions of gain at least $k$. Let $\Pi^*$ be one that has the largest number
of installed units among them, and let $\cB$ be the set of units blocked in $\Pi^*$.

\begin{lemma}[blocked units]\label{lem:blocked}
$\cB\neq\emptyset$, and
\begin{enumerate}[label=(K\arabic*)]
\item $\gain(\Pi^*)=k$;
\item no class of $\Pi^*$ is contained in a single blocked unit;
\item for every nonempty $W\subseteq\cB$, at most $|W|-1$ classes of $\Pi^*$ are contained in $V(W)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose all units were installed. Then the other classes of $\Pi^*$ partition $O$. Since $H[O]$ is triangle-free, they
are singletons and disjoint edges, so their gain is at most $\mu$, and $\gain(\Pi^*)\le\beta<k$, a contradiction.

Now let $W$ be a nonempty subset of $\cB$. An installed unit is a class disjoint from $V(W)$, so it is still a class of
$\Pi^*_W$; and the units of $W$ are classes of $\Pi^*_W$ as well. So $\Pi^*_W$ has more installed units than $\Pi^*$, and
by the choice of $\Pi^*$ its gain is at most $k-1$. By Lemma~\ref{lem:identity},
\[
|\{C\in\Pi^*: C\subseteq V(W)\}|=\gain(\Pi^*_W)-\gain(\Pi^*)+|W|\le k-1-\gain(\Pi^*)+|W|\le |W|-1,
\]
which is (K3). For $W=\{Q\}$ this gives (K2), and also $\gain(\Pi^*)\le k$, which together with $\gain(\Pi^*)\ge k$
gives (K1).
\end{proof}

\paragraph{Three kinds of classes.}
Let $C$ be a class of $\Pi^*$ that is not a unit. If $C$ contains a vertex of a unit $Q$, then $Q$ is blocked, since an
installed unit is a class different from $C$. We distinguish three kinds of classes.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \emph{Installed units.}
\item \emph{Classes that are not units and contain no packed vertex}, that is, $C\cap(V_3\cup\dots\cup V_L)=\emptyset$.
Then $C\setminus A$ is a clique of the triangle-free graph $H[O]$, so $|C\setminus A|\le 2$. Since $A\subseteq S$,
such classes are $S$-compatible whatever the sampling does. Let $r$ be the number of such classes with $C\subseteq A$.
\item \emph{Typed classes}: classes that are not units and contain a packed vertex. The \emph{type} of such a class $C$ is
$\tau=(i_L,\dots,i_3;\,o)$, where $i_j=|C\cap V_j|$ counts its vertices in layer $j$ and $o=|C\cap O|$ its unpacked
vertices outside $A$. Let $|\tau|=\sum_j i_j+o=|C\setminus A|$, $g_\tau=|\tau|-1$, and
$\supp(\tau)=\{j:i_j>0\}$.
\end{enumerate}
For instance, in Figure~\ref{fig:blocked} the three shaded triangles are typed classes of type $(1;2)$: one vertex of
the triangle layer and two unpacked vertices.

By Observation~\ref{obs:free}, $C\cap V(H_{j+1})$ is a clique of the $K_{j+1}$-free graph $H_{j+1}$, and $C\cap O$ is a
clique of the triangle-free graph $H[O]$. Hence every type is \emph{valid}:
\[
o\le 2,\qquad \sum_{j'\le j}i_{j'}+o\le j\quad(3\le j\le L),\qquad \sum_j i_j\ge 1.
\]
For $L=3,\dots,8$ there are $6,25,87,294,998,3429$ valid types.

\paragraph{Survival probability.}
A typed class of type $\tau$ is $S$-compatible if and only if at most $2-o$ of its packed vertices are not sampled; its
vertices in $A$ are always in $S$. Let $\pi_\tau$ be the probability of this event, where a vertex of $V_j$ is sampled with
probability $q_j$. An installed unit of layer $j$ is $S$-compatible if and only if at most two of its $j$ vertices are not
sampled, which has probability $e^{-\gamma_j}$ with
\[
\gamma_j=-\ln\Pr[\Bin(j,1-q_j)\le 2].
\]
Installed large cliques and classes of kind (ii) are always $S$-compatible. Classes are disjoint and vertices are sampled
independently. Writing $n_\tau$ for the number of typed classes of type $\tau$, and $s_j$ and $t_j$ for the numbers of
installed and blocked cliques of $\cK_j$, we obtain
\begin{equation}\label{eq:prob}
-\ln\Pr[\Pi^*\text{ is $S$-compatible}]=\sum_j \gamma_j s_j+\sum_\tau(-\ln\pi_\tau)\,n_\tau .
\end{equation}

\paragraph{The constraints.}
Let $x$ be the number of vertices in blocked large cliques, and $u$ the total gain of installed large cliques.

\begin{lemma}[constraints]\label{lem:R}
The nonnegative numbers $n_\tau,s_j,t_j,\mu,x,u,r$ satisfy:
\begin{enumerate}[label=(R\arabic*),leftmargin=*]
\item $\sum_\tau g_\tau n_\tau+\sum_j(j-1)s_j+x+u-r\le k$;
\item $\sum_\tau i_j(\tau)\,n_\tau=j\,t_j$ for every $j$;
\item $\sum_{\tau:\,|\tau|=1}n_\tau\le x$;
\item $\sum_{\tau:\,o(\tau)=0,\ \supp(\tau)\subseteq J}n_\tau+r\le\sum_{j\in J}t_j+\frac{x}{L+1}$ for every
$J\subseteq\{3,\dots,L\}$;
\item $\sum_{\tau:\,o(\tau)=2}n_\tau\le \mu$;
\item $\sum_{\tau\in T_j}n_\tau\le t_j$ for every $j$, where
$T_j=\{\tau: i_j(\tau)=1,\ \sum_{j'\le j}i_{j'}(\tau)+o(\tau)=j\}$;
\item $u+\frac{L}{L+1}x+\sum_j(j-1)(s_j+t_j)+\mu\le \beta$.
\end{enumerate}
\end{lemma}

In words: (R1) counts the gain of $\Pi^*$; (R2) counts the vertices of blocked units; (R3) and (R4) come from (K2) and
(K3); (R5) uses that $H[O]$ is triangle-free; (R6) uses swap-optimality; and (R7) compares with the base gain.

\begin{proof}
(R1) By (K1), $k=\sum_{C\in\Pi^*}(|C|-1)$. Installed units contribute $\sum_j(j-1)s_j+u$. Every vertex of a blocked
large clique lies in a class that is not a unit, and conversely every vertex of $A$ in such a class lies in a blocked
large clique. Hence $\sum_{C}|C\cap A|=x$, where the sum is over the classes that are not units. For such a class,
$|C|-1=(|C\setminus A|-1)+|C\cap A|$ if $C\not\subseteq A$, and $|C|-1=|C\cap A|-1$ if $C\subseteq A$. Typed classes
have $|C\setminus A|-1=g_\tau$; classes of kind (ii) with $C\not\subseteq A$ have $|C\setminus A|-1\ge0$; and there are
$r$ classes with $C\subseteq A$. Adding up gives (R1).

(R2) Every vertex of a blocked clique of $\cK_j$ lies in a typed class, and every vertex of $V_j$ in a typed class lies in
a blocked clique of $\cK_j$. Both sides count these vertices.

(R3) If $|\tau|=1$, then $C\setminus A$ is a single vertex of a blocked unit $Q$. By (K2), $C\not\subseteq Q$, so $C$
contains a vertex of $A$. These vertices are distinct for distinct classes and lie in blocked large cliques.

(R4) Let $W$ consist of the blocked cliques of the layers in $J$ and the blocked large cliques. Every class counted on the
left lies inside $V(W)$. If $W=\emptyset$ the left side is $0$; otherwise (K3) bounds it by $|W|-1$. Finally
$|W|\le\sum_{j\in J}t_j+x/(L+1)$, because large cliques have at least $L+1$ vertices.

(R5) If $o(\tau)=2$, the two vertices of $C\cap O$ form an edge of $H[O]$. These edges are disjoint for distinct
classes, so they form a matching of $H[O]$.

(R6) If $\tau\in T_j$, then $C\cap V(H_{j+1})$ is a $j$-clique of $H_{j+1}$ that meets $V_j$ in exactly one vertex, and
this vertex lies in a blocked clique $Q\in\cK_j$. If two such classes met the same $Q$, they would give two disjoint
$j$-cliques of $H_{j+1}$ meeting $V_j$ only in $Q$, contradicting swap-optimality.

(R7) We have $\beta=g_A+\sum_j(j-1)p_j+\mu$ and $p_j=s_j+t_j$. The gain $g_A$ consists of $u$ and of the gain of the
blocked large cliques; a large clique with $c\ge L+1$ vertices has gain $c-1\ge\frac{L}{L+1}c$.
\end{proof}

\section{From a probability bound to a running time}\label{sec:time}

The algorithm cannot compute $\Pi^*$, but it does not need to: it is enough that some trial makes $\Pi^*$
$S$-compatible. One trial costs $2^{|S|}$ up to polynomial factors, and
\begin{equation}\label{eq:E}
\mathbb E\bigl[2^{|S|}\bigr]=2^{|A|}\prod_j(1+q_j)^{jp_j}.
\end{equation}
The following lemma, used for both theorems, turns a lower bound on the survival probability of $\Pi^*$ into a bound on
the running time.

\begin{lemma}\label{lem:time}
Let $y_g,y_\beta\ge0$ be constants, and for an input let
\[
\ell=y_gk+y_\beta\beta-\sum_j jp_j\ln(1+q_j)-|A|\ln 2 .
\]
Assume that (P) for every yes-instance with $\beta<k$, the partition $\Pi^*$ is $S$-compatible with probability at least
$e^{-\ell}$; and (E) $\mathbb E[2^{|S|}]\le e^{(y_g+y_\beta)\beta}$ for every input. Let $N$ be any integer with
$3e^{\ell}\le N\le 12e^{\ell}+1$. Then $\mathrm{ALG}_L(q)$ answers \emph{yes} on every yes-instance with probability at
least $1-e^{-3}-2^{-n}$, and its expected running time is $\Ostar\bigl(e^{(y_g+y_\beta)k}\bigr)$.
\end{lemma}
\begin{proof}
If $\beta\ge k$ the algorithm answers yes in (A4). Otherwise, by (P), the probability that no trial makes $\Pi^*$
$S$-compatible is at most $(1-e^{-\ell})^N\le\exp(-Ne^{-\ell})\le e^{-3}$. If $\Pi^*$ is $S$-compatible, then
$\theta_S(H)\le|\Pi^*|=n-k$. In the first such trial, Lemma~\ref{lem:Scompat} returns $\theta_S(H)\le n-k$ with
probability at least $1-2^{-n}$, and the algorithm answers yes.

\emph{Time.} By \eqref{eq:E} and the definition of $\ell$, $e^{\ell}\,\mathbb E[2^{|S|}]=e^{y_gk+y_\beta\beta}$.
Hence the expected total work is, up to polynomial factors,
\[
N\cdot\mathbb E[2^{|S|}]\le 12e^{y_gk+y_\beta\beta}+\mathbb E[2^{|S|}]\le 12e^{(y_g+y_\beta)k}+e^{(y_g+y_\beta)\beta},
\]
and both terms are at most $12e^{(y_g+y_\beta)k}$ because $\beta<k$.

\emph{Computing $N$.} $N$ depends only on quantities known to the algorithm ($k$, $\beta$, $p_j$, $|A|$) and on fixed
constants, and no floating-point value of $\ell$ is needed. Since $k$, $\beta$ and $\sum_jjp_j$ are at most $n$, rational
approximations of $y_g/\ln 2$, $y_\beta/\ln2$ and $\log_2(1+q_j)$ with error at most $1/(6n)$ give a rational $\ell'$ with
$\ell/\ln2\le\ell'\le\ell/\ln2+1$, and $N=\lceil 3\cdot 2^{\lceil\ell'\rceil}\rceil$ is admissible. It has $O(n)$ bits.
\end{proof}

\begin{remark}[expected versus worst-case time]
Stop the algorithm and answer \emph{no} once its total work exceeds four times the bound of Lemma~\ref{lem:time}. By
Markov's inequality this adds at most $1/4$ to the error probability, so the error stays below $1/2$, and the running
time becomes a worst-case bound. Repeating the algorithm reduces the error further.
\end{remark}

\section{Proof of Theorem~\ref{thm:hand}}\label{sec:hand}

Take $L=3$, $q_3=\frac12$, and an arbitrary inclusion-maximal triangle packing in (A2). There is one layer; write $p$,
$s$, $t$ for $p_3$, $s_3$, $t_3$, and $i(\tau)$ for $i_3(\tau)$. We apply Lemma~\ref{lem:time} with
\[
y_g=y_\beta=\omega:=\tfrac23\ln 2,\qquad\text{so that}\qquad
\ell=\omega(k+\beta)-3p\ln\tfrac32-|A|\ln 2,\quad e^{(y_g+y_\beta)k}=2^{4k/3}.
\]

\emph{Condition (E).} By \eqref{eq:E}, $\mathbb E[2^{|S|}]=2^{|A|}(\frac32)^{3p}$. Here $|A|\le\frac43g_A$ and
$(\frac32)^3<2^{8/3}$, so $\mathbb E[2^{|S|}]\le 2^{\frac43(g_A+2p)}\le 2^{\frac43\beta}=e^{2\omega\beta}$.

\emph{Condition (P).} A triangle class survives the sampling with probability $\frac78$, so $\gamma_3=\ln\frac87$. The
valid types $(i;o)$ satisfy $i\ge1$, $o\le2$ and $i+o\le3$; there are six of them. Their survival probabilities follow
from the rule that at most $2-o$ of the $i$ packed vertices may be unsampled:
\[
\pi_{(1;0)}=\pi_{(2;0)}=\pi_{(1;1)}=1,\qquad \pi_{(3;0)}=\tfrac78,\qquad \pi_{(2;1)}=\tfrac34,\qquad \pi_{(1;2)}=\tfrac12.
\]
We only need five of the constraints of Lemma~\ref{lem:R}, namely (R1), (R2), (R4) with $J=\{3\}$, (R5) and (R7). For
$L=3$ they read
\begin{align*}
\text{(R1)}\quad&\textstyle\sum_\tau g_\tau n_\tau+2s+x+u-r\le k,\\
\text{(R2)}\quad&\textstyle\sum_\tau i(\tau)\,n_\tau-3t=0,\\
\text{(R4)}\quad&\textstyle\sum_{\tau:\,o(\tau)=0}n_\tau+r-t-\frac x4\le 0,\\
\text{(R5)}\quad&\textstyle\sum_{\tau:\,o(\tau)=2}n_\tau-\mu\le 0,\\
\text{(R7)}\quad&\textstyle u+\frac34x+2s+2t+\mu\le\beta.
\end{align*}
Multiply the equation (R2) by $z:=\frac12\ln\frac43-\omega$ and each of the four inequalities by $\omega$, and
add everything. The right-hand side becomes $\omega(k+\beta)$. On the left, the coefficient of each variable is:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
variable & coefficient & value\\
\midrule
$s$ & $2\omega+2\omega$ & $\frac83\ln2\approx1.848$\\
$t$ & $2\omega-\omega-3z$ & $\frac83\ln2-\frac32\ln\frac43\approx1.417$\\
$\mu$ & $\omega-\omega$ & $0$\\
$x$ & $\omega-\frac14\omega+\frac34\omega$ & $\ln 2$\\
$u$ & $\omega+\omega$ & $\frac43\ln2$\\
$r$ & $-\omega+\omega$ & $0$\\
$n_\tau$ & $\omega g_\tau+z\,i(\tau)+\omega[o(\tau)=0]+\omega[o(\tau)=2]$ & see below\\
\bottomrule
\end{tabular}
\end{center}
Using $\omega+z=\frac12\ln\frac43$, the coefficients of the $n_\tau$ compare with $-\ln\pi_\tau$ as follows.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
type $(i;o)$ & $g_\tau$ & coefficient of $n_\tau$ & $-\ln\pi_\tau$\\
\midrule
$(1;0)$ & $0$ & $z+\omega=\frac12\ln\frac43\approx0.144$ & $0$\\
$(2;0)$ & $1$ & $2\omega+2z=\ln\frac43\approx0.288$ & $0$\\
$(3;0)$ & $2$ & $3\omega+3z=\frac32\ln\frac43\approx0.432$ & $\ln\frac87\approx0.134$\\
$(1;1)$ & $1$ & $\omega+z=\frac12\ln\frac43\approx0.144$ & $0$\\
$(2;1)$ & $2$ & $2\omega+2z=\ln\frac43\approx0.288$ & $\ln\frac43\approx0.288$\\
$(1;2)$ & $2$ & $3\omega+z=\frac43\ln2+\frac12\ln\frac43\approx1.068$ & $\ln2\approx0.693$\\
\bottomrule
\end{tabular}
\end{center}
So the coefficient of every $n_\tau$ is at least $-\ln\pi_\tau$. Moreover the coefficient of $s$ is at least
$3\ln\frac32+\ln\frac87\approx1.350$, and that of $t$ at least $3\ln\frac32\approx1.216$. All variables are nonnegative,
so replacing coefficients by smaller ones keeps the inequality:
\[
\sum_\tau(-\ln\pi_\tau)n_\tau+\Bigl(3\ln\tfrac32+\ln\tfrac87\Bigr)s+3\ln\tfrac32\,t+x\ln2+\tfrac43u\ln 2\le\omega(k+\beta).
\]
By \eqref{eq:prob}, the first term plus $s\ln\frac87$ equals $-\ln\Pr[\Pi^*\text{ is $S$-compatible}]$. Moreover
$s+t=p$, and $|A|\le x+\frac43u$, because the blocked large cliques have $x$ vertices and the installed ones, of total
gain $u$, have at most $\frac43u$ vertices. Therefore
\[
-\ln\Pr[\Pi^*\text{ is $S$-compatible}]\le\omega(k+\beta)-3p\ln\tfrac32-|A|\ln2=\ell,
\]
which is condition (P). Lemma~\ref{lem:time} gives expected time $\Ostar(2^{4k/3})$, and the remark after it gives the
worst-case bound. This proves Theorem~\ref{thm:hand}. \qed

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

For larger $L$ we add the constraints (R1)--(R7) with weights in the same way. There are now many types, and finding good
weights is a linear program. The following proposition states which weights are admissible.

\begin{proposition}[dual certificates]\label{prop:dual}
Let $y_g,y_1,y_\mu,y_\beta\ge 0$, $y_J\ge 0$ for $J\subseteq\{3,\dots,L\}$, $y_{\sw,j}\ge 0$ and $z_j\in\mathbb R$ for
$3\le j\le L$ satisfy, with $Y=\sum_Jy_J$:
\begin{enumerate}[leftmargin=*]
\item[(n)] for every valid type $\tau$:\quad
$g_\tau y_g+\sum_ji_j(\tau)z_j+[|\tau|=1]\,y_1+[o(\tau)=0]\sum_{J\supseteq\supp(\tau)}y_J+[o(\tau)=2]\,y_\mu
+\sum_{j:\,\tau\in T_j}y_{\sw,j}\ \ge\ -\ln\pi_\tau$;
\item[(s)] for every $j$:\quad $(j-1)(y_g+y_\beta)\ge j\ln(1+q_j)+\gamma_j$;
\item[(t)] for every $j$:\quad $(j-1)y_\beta-jz_j-\sum_{J\ni j}y_J-y_{\sw,j}\ge j\ln(1+q_j)$;
\item[($\mu$)] $y_\beta\ge y_\mu$;\qquad
\textup{(x)} $y_g-y_1-\frac{Y}{L+1}+\frac{L}{L+1}y_\beta\ge\ln 2$;\qquad
\textup{(u)} $y_g+y_\beta\ge\frac{L+1}{L}\ln 2$;\qquad
\textup{(r)} $Y\ge y_g$.
\end{enumerate}
Then conditions (P) and (E) of Lemma~\ref{lem:time} hold. Consequently $\mathrm{ALG}_L(q)$, with $N$ as in that lemma,
answers \emph{yes} on every yes-instance with probability at least $1-e^{-3}-2^{-n}$, and its expected running time is
$\Ostar\bigl(e^{(y_g+y_\beta)k}\bigr)$.
\end{proposition}
\begin{proof}
\emph{(P).} Multiply (R1)--(R7) by $y_g$, $z_j$, $y_1$, $y_J$, $y_\mu$, $y_{\sw,j}$ and $y_\beta$ respectively and add
them up. The multipliers of inequalities are nonnegative, and (R2) is an equation, so $z_j$ may have any sign. The
right-hand side is $y_gk+y_\beta\beta$. On the left, the coefficient of $n_\tau$ is the left side of (n); that of $s_j$ is
$(j-1)(y_g+y_\beta)$; that of $t_j$ is the left side of (t); that of $\mu$ is $y_\beta-y_\mu$; that of $x$ is the left side
of (x); that of $u$ is $y_g+y_\beta$; and that of $r$ is $Y-y_g$. All these variables are nonnegative, so the conditions
give
\[
\sum_\tau(-\ln\pi_\tau)n_\tau+\sum_j\bigl(j\ln(1+q_j)+\gamma_j\bigr)s_j+\sum_jj\ln(1+q_j)\,t_j+x\ln2
+\tfrac{L+1}{L}u\ln 2\ \le\ y_gk+y_\beta\beta .
\]
Since $|A|\le x+\frac{L+1}{L}u$ and $p_j=s_j+t_j$, \eqref{eq:prob} gives
$-\ln\Pr[\Pi^*\text{ is $S$-compatible}]\le\ell$.

\emph{(E).} By (u), $|A|\ln 2\le\frac{L+1}{L}g_A\ln 2\le(y_g+y_\beta)g_A$. By (s), $j\ln(1+q_j)\le(j-1)(y_g+y_\beta)$.
Hence, by \eqref{eq:E}, $\ln\mathbb E[2^{|S|}]\le(y_g+y_\beta)\bigl(g_A+\sum_j(j-1)p_j\bigr)\le(y_g+y_\beta)\beta$.
\end{proof}

\begin{remark}
The conditions of Proposition~\ref{prop:dual} are the dual feasibility conditions of the linear program that maximises
the left-hand side of the last displayed inequality subject to (R1)--(R7), scaled to $k=1$. A dual solution certifies the
bound regardless of how it was found. For $L=3$, the weights of Section~\ref{sec:hand} are such a solution, with
$y_g=y_\beta=y_\mu=y_{\{3\}}=\omega$, $z_3=z$ and all other values $0$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $L=8$ with swap-optimal packings and
\[
(q_8,q_7,q_6,q_5,q_4,q_3)=\Bigl(\tfrac{121}{125},\tfrac{479}{500},\tfrac{231}{250},\tfrac{87}{100},\tfrac{143}{200},
\tfrac{249}{500}\Bigr).
\]
Appendix~\ref{app:cert} lists a solution $(y,z)$. It satisfies all $3429+16=3445$ conditions of
Proposition~\ref{prop:dual}: one condition (n) for each of the $3429$ valid types, conditions (s) and (t) for six values
of $j$, and ($\mu$), (x), (u), (r). Moreover $e^{y_g+y_\beta}\le 2.24681235$. Section~\ref{sec:checks} explains how this
was verified. The preprocessing (A1)--(A3) takes time $n^{O(L)}$ by Observation~\ref{obs:swap}.
\end{proof}

\begin{remark}[other packings]
With the same analysis, arbitrary maximal packings (no constraint (R6)) give $\Ostar(2.26138^k)$. Maximum
$K_j$-packings in every layer satisfy the stronger constraint $\sum_{\tau:\ \sum_{j'\le j}i_{j'}+o=j}n_\tau\le t_j$ and
give $\Ostar(2.23615^k)$. Such packings can be computed within the time bound using the narrow-sieve packing algorithm of
Bj\"orklund, Husfeldt, Kaski and Koivisto~\cite{BHKK17}, but this result depends on that external theorem, so we do not
state it as a theorem here.
\end{remark}

\section{Limits of the method and open problems}\label{sec:limits}

\paragraph{The ideal case.}
Suppose every unit were installed. Then a layer of $j$-cliques would cost
\[
\lambda_j=\min_{q}\Bigl(\frac{(1+q)^j}{\Pr[\Bin(j,1-q)\le 2]}\Bigr)^{1/(j-1)}
\]
per saved color, if, as in our analysis, a trial counts as successful only when one fixed optimal partition becomes
$S$-compatible. Numerically $\lambda_3=2\sqrt2-1\approx1.8284$, $\lambda_4\approx1.9360$, $\lambda_6\approx1.9850$,
$\lambda_8\approx1.9964$, $\lambda_{10}\approx2.0002$ and $\lambda_{20}\approx2.0028$. So even in this ideal case, an
analysis of independent sampling of packed cliques that follows a single optimal partition does not give $2^k$ for large
cliques.

\paragraph{The worst case of the analysis.}
For $L=8$ and the chosen $q$, the value $2.2468$ is the worst case \emph{of our analysis}. In the extremal solutions of
the linear program, the adversary splits units that are sampled with high probability into many small classes. The
sampling rate depends on the size of the unit, while the cost is paid according to the size of the class, and (R4) allows
about one class without unpacked vertices per unit. We do not know whether the algorithm itself needs this much time on
any input, since a trial may also succeed through other partitions. It does need time $2.18^k$ on some inputs:

\begin{remark}[a lower bound for the algorithm]\label{rem:lower}
Let $F$ consist of a clique $\{d_1,\dots,d_4\}$ and four triangles $\{d_i,e_i,f_i\}$, and let $H_t$ be the disjoint union
of $F$ and $t$ copies of $K_9$. For $\mathrm{ALG}_8(q)$, step (A1) removes the copies of $K_9$, so $|A|=9t$. Then
$\cK_4=\{\{d_1,\dots,d_4\}\}$, the other packings are empty, $\mu=4$ and $\beta=8t+7$. The four triangles give
$\gain(H_t)=8t+8$, and no more, since $\{e_1,\dots,e_4\}$ is independent. For $k=8t+8$ the algorithm reaches (A5), and
every trial runs the algorithm of Lemma~\ref{lem:Scompat} with $|S|\ge 9t$, which evaluates a Pfaffian for each of the
$2^{|S|}$ sets $X\subseteq S$. So the running time is at least $2^{9t}=2^{9(k-8)/8}$. Hence, for the algorithm as
described, the worst case lies between $2.1810^k$ and $2.2469^k$ up to polynomial factors. In the same way, $t$ copies of
$K_4$ together with a triangle carrying three triangles $\{d_i,e_i,f_i\}$, packed first, show that the bound $2^{4k/3}$
of Theorem~\ref{thm:hand} is attained by $\mathrm{ALG}_3$ with that maximal packing.
\end{remark}

\paragraph{Comparison with Akmal and Koana.}
Our algorithm does not beat theirs on every input. On the disjoint union of $F$ and $t$ copies of $K_4$, every $K_4$
forms a unit of layer $4$ sampled at rate $q_4$, and the expected work grows like $\bigl((1+q_4)^{4}\bigr)^{k/3}\approx2.05^k$,
whereas their algorithm packs one co-triangle per $K_4$ and needs about $2^k$. Our improvement concerns the worst case.

\paragraph{Why $2^k$ is hard.}
If $H$ is $K_{j+1}$-free and has $jp$ vertices, then $\gain(H)\ge(j-1)p$ holds if and only if $H$ has a perfect
$K_j$-packing: every class has at most $j$ vertices, so at least $p$ classes are needed, and the gain is $jp-|\Pi|$. An
$\Ostar(2^k)$ algorithm for \textsc{Dual Coloring} would therefore decide perfect $K_j$-packing in $K_{j+1}$-free graphs
in time $\Ostar(2^{(1-1/j)|V|})$, for every fixed $j$. This is not a hardness result, but it shows that $2^k$ would
require techniques that also give such packing algorithms.

\paragraph{Open problems.}
(1) Is there an $\Ostar(2^k)$ algorithm, as asked in~\cite{AK25}? (2) Can the mismatch between the sampling rate (chosen
per unit) and the cost (paid per class) be removed, for instance by sampling rates that depend on more than the layer?
(3) Is there a deterministic algorithm faster than $\Ostar(2^{3k/2})$?

\section{Computer verification}\label{sec:checks}

\paragraph{The certificate of Theorem~\ref{thm:main}.}
The verifier enumerates the valid types itself. It computes $\pi_\tau$ and $\Pr[\Bin(j,1-q_j)\le 2]$ as exact rationals,
and evaluates every logarithm and the final exponential in $80$-digit interval arithmetic. A condition is accepted only
if the lower end of the interval of (left side $-$ right side) is nonnegative. The smallest slack is about $10^{-9}$, and
the reported constant is the upper end of the interval of $e^{y_g+y_\beta}$, namely $2.2468123409$. The verifier was
written from the statement of Proposition~\ref{prop:dual} alone, and it uses only Python with the \texttt{mpmath}
library. The proof of Theorem~\ref{thm:hand} does not depend on any computation.

\paragraph{Tests.}
We also implemented the analysis and the algorithm and tested them on small graphs. In $11{,}512$ cases (a graph, a value of $k$ and a
partition $\Pi^*$) we enumerated all clique partitions and checked (K1)--(K3) and (R1)--(R7) directly. The algorithm of Lemma~\ref{lem:Scompat} agreed
with brute force on $1{,}800$ random pairs $(H,S)$. In $27{,}558$ runs of the complete algorithm, compared with exact
solvers including an independent integer-programming solver, no answer was wrong. These runs include inputs constructed
so that only the sampling phase can answer yes, and an input on which (A1) and all six layers are active. For $539$
triples (graph, certificate, $k$) the exact success probability of a trial was at least $e^{-\ell}$. These tests guard against errors in modelling
and implementation on small inputs. They do not replace the proofs and say nothing about the asymptotic running time.
Programs and raw results are in the folder \texttt{anc/} (Appendix~\ref{app:anc}).

\section*{Data availability}
The certificates (JSON), the verifier, the test programs and their outputs are in the folder \texttt{anc/} of the
source of this work; Appendix~\ref{app:anc} describes them.

\appendix
\section{The certificate of Theorem~\ref{thm:main}}\label{app:cert}

$L=8$, swap-optimal packings, $q$ as in Section~\ref{sec:main}. The values are decimal numbers and are read exactly. They
come from a floating-point solution of the linear program, to which small safety margins (of order $10^{-9}$) were added.
The certificate is verified exactly as printed, so how it was obtained plays no role. In the supplementary files the
variables $y_\beta$, $y_\mu$ and $y_{\sw,j}$ are called \texttt{y\_b}, \texttt{y\_m} and \texttt{y\_p}, and condition (t)
is called (b).

\begin{center}
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
$y_g$ & $0.24245908096015562$ & $y_1$ & $0.026419457180054982$\\
$y_\mu$ & $0.5670533883723446$ & $y_\beta$ & $0.5670533933723446$\\
\midrule
$z_8$ & $-0.20295333965532605$ & $y_{\sw,8}$ & $0$\\
$z_7$ & $-0.215099521745697$ & $y_{\sw,7}$ & $0.015547944796816981$\\
$z_6$ & $-0.2163637851133576$ & $y_{\sw,6}$ & $0.016743046814220536$\\
$z_5$ & $-0.21577392459976985$ & $y_{\sw,5}$ & $0.027712390402778952$\\
$z_4$ & $-0.15787943229857948$ & $y_{\sw,4}$ & $0.04324143238795741$\\
$z_3$ & $-0.02609529284679801$ & $y_{\sw,3}$ & $0$\\
\midrule
$y_\emptyset$ & $0.052190585693596026$ & $y_{\{6\}}$ & $0.0005898605135877255$\\
$y_{\{5,6,7\}}$ & $0.012820584944443686$ & $y_{\{5,6,7,8\}}$ & $0.045073907356746684$\\
$y_{\{4,5,6,8\}}$ & $0.000674402854072876$ & $y_{\{4,5,6,7,8\}}$ & $0.1311097365977086$\\
$y_{\{3,4,5,6,7,8\}}$ & $0.000000004$ & all other $y_J$ & $0$\\
\bottomrule
\end{tabular}
\end{center}

$y_g+y_\beta=0.80951247433250022$ and $e^{y_g+y_\beta}<2.24681235$.

\section{Programs and data}\label{app:anc}

The folder \texttt{anc/} contains the following files. All programs use Python~3.8 or later; the verifier needs
\texttt{mpmath}, and the programs in \texttt{anc/adversarial/} also need \texttt{networkx} and \texttt{scipy} (version
1.9 or later).
\begin{itemize}[leftmargin=*]
\item \texttt{certificates/}: the certificates of Theorems~\ref{thm:hand} and~\ref{thm:main} (JSON).
\item \texttt{code/verify\_certificate.py}: the verifier of Section~\ref{sec:checks}.
\item \texttt{code/exhaustive\_tests.py}: checks (K1)--(K3) and (R1)--(R7) on all partitions of small graphs.
\item \texttt{code/pfaffian\_test.py}: the algorithm of Lemma~\ref{lem:Scompat} against brute force.
\item \texttt{code/end\_to\_end\_tests.py}: the complete algorithm against exact chromatic numbers.
\item \texttt{adversarial/}: tests against an integer-programming solver, exact success probabilities, an instance
with all layers active, a search for near-worst instances, and the comparison with the algorithm of Akmal and Koana.
\item \texttt{results/}: the outputs of all these programs (\texttt{.log}) and raw data (\texttt{.json}).
\end{itemize}

\paragraph{Numbering.} The programs and their outputs were written for an earlier version of this paper and use its
numbering and notation. The correspondence is:
Lemma~3.1 $\to$ Lemma~\ref{lem:Scompat};
Proposition~5.4 $\to$ Proposition~\ref{prop:dual} (conditions (n), (s), (b), (m), (x), (u), (r) $\to$ (n), (s), (t),
($\mu$), (x), (u), (r));
Theorem~1.1 ($2.2469^k$) $\to$ Theorem~\ref{thm:main};
Theorem~1.2 ($2^{4k/3}$) $\to$ Theorem~\ref{thm:hand};
Section~7 $\to$ Section~\ref{sec:checks};
Remark~8.1 $\to$ Remark~\ref{rem:lower}.
In the notation: $b\to\beta$, $b_j\to t_j$, $B_j\to V_j$, $m\to\mu$, $\mathcal P_j\to\mathcal K_j$, $l\to o$,
$c_j\to\gamma_j$, \texttt{y\_b} $\to y_\beta$, \texttt{y\_m} $\to y_\mu$, \texttt{y\_p} $\to y_{\sw,j}$.

\end{document}